\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={An inverse theorem for higher-degree Davenport constants over prime-power rings},
 pdfauthor={Robert Barritz},pdfsubject={Preprint, version 1, 27 October 2026}}
\newtheorem{candidate}{Candidate Theorem}
\newtheorem{corollary}[candidate]{Candidate Corollary}
\newtheorem{lemma}[candidate]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[candidate]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\vp}{v_p}
\newcommand{\symm}{e_m}
\PaperTitle{An inverse theorem for higher-degree Davenport constants over prime-power rings}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{27 October 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $q=p^r$ and $m=p^s$, where $p$ is prime and $r,s\ge1$.
Put $D=m(q-1)$. We give a candidate proof that a sequence over $\Z/q\Z$
of length at least $D+1$, whose $m$th elementary symmetric sum is nonzero
on every selected subsequence of size between $m$ and $D$, must be constant
at a unit. This implies the inverse classification asked for by
Caro--Girard--Schmitt at the extremal length $mq-1$.
The initial modulo-$p$ step refines their Baker--Schmidt parity method at
its degree boundary. The proposed contribution is a coefficient comparison
that lifts agreement through successive $p$-adic digits.
The principal results retain candidate status under AIM-R v2.6.
\end{abstract}
\PaperAssuranceStatus{The principal results,
Theorem~\ref{thm:window} and Corollary~\ref{cor:inverse},
have candidate status under AIM-R v2.6 Accepted~\cite{AIMR};
the established-status threshold has not been met.
The claims concern the shared-prime-power parameters and precise
selected-size window stated in Theorem~\ref{thm:window}.}

\section{The inverse question}

For a sequence $S=(a_1,\ldots,a_\ell)$ in a commutative ring and an index
set $T\subseteq\{1,\ldots,\ell\}$, write
\[
 \symm(a_T)=\sum_{\substack{J\subseteq T\\|J|=m}}\prod_{j\in J}a_j.
\]
Entries may repeat but keep distinct positions; symmetry of $\symm$ makes
this equivalent to the usual multiset convention. The sequence is
\emph{$m$-zero-free} if $\symm(a_T)\ne0$ whenever $|T|\ge m$.

The higher-degree Davenport constant is the least length at which every
sequence over the given ring fails to be $m$-zero-free.
Caro, Girard and Schmitt proved that it satisfies
\[
 \mathsf D(\Z/p^r\Z,p^s)=p^{r+s}
\]
and asked whether the zero-free sequences one term below this threshold
are precisely the constant sequences at additive generators
\cite[Theorem 2.7 and Problem 5.4]{CGS}. Such generators are exactly the
units of $\Z/p^r\Z$. The threshold guarantees cancellation somewhere;
the inverse question asks which sequences avoid it almost to the threshold.

We use the following weaker hypothesis. The conclusion concerns all entries,
although only a bounded range of selected sizes is tested.

\begin{candidate}\label{thm:window}
Let $p$ be prime, $r,s\ge1$, $q=p^r$, $m=p^s$ and $D=m(q-1)$.
Let $S=(a_1,\ldots,a_\ell)$ be a finite sequence over $\Z/q\Z$ with
$\ell\ge D+1$. Then
\begin{equation}\label{eq:window}
 \symm(a_T)\not\equiv0\pmod q
 \qquad\text{for every }T\text{ with }m\le |T|\le D
\end{equation}
if and only if all entries of $S$ equal one unit modulo $q$.
No relation $s\le r$ is assumed.
\end{candidate}

\begin{corollary}\label{cor:inverse}
For the same $p,r,s,q,m$, the $m$-zero-free sequences of length $mq-1$
over $\Z/q\Z$ are exactly the constant sequences at units.
\end{corollary}

The restriction on selected sizes in Theorem~\ref{thm:window} matters:
if $\ell\ge mq$, a constant unit sequence has zero $m$th symmetric sum
on an $mq$-set. We make no claim here about optimality of $D+1$, or a
universal sharpness theorem for the upper tested size $D$.

The proof uses standard binomial residue indicators, Boolean finite
differences, Lucas's congruence, Vandermonde convolution, and the
valuations of Legendre and Kummer. Its first-residue step is an elementary
boundary refinement of the Baker--Schmidt parity method used in
\cite[Theorems 2.1--2.2]{CGS}.
The argument first evaluates a Boolean coefficient at the degree boundary
$D$, forcing units and a common residue modulo $p$; this already finishes
the case $r=1$. At each higher digit, comparison with a constant baseline
produces a polynomial whose unique highest-degree coefficient forces
equal next-digit residues by one-index exchanges. The minimum
representative supplies a zero residue, so all those residues vanish.
Iteration reaches agreement modulo $q$. This lifting step, rather than
a new zero-counting principle, is the additional mechanism.

\section{Boolean coefficients and the constant baseline}

For $I\subseteq\{1,\ldots,\ell\}$, let $X_I=\prod_{i\in I}X_i$.
If $F$ is integer-valued on $\{0,1\}^\ell$, its unique multilinear
representative has integral coefficient
\begin{equation}\label{eq:mobius}
 c_I(F)=\sum_{J\subseteq I}(-1)^{|I|-|J|}F(\mathbf1_J)
\end{equation}
on $X_I$. Indeed, evaluation on $\mathbf1_J$ gives a sum of coefficients
over subsets of $J$, and Boolean M\"obius inversion gives
\eqref{eq:mobius}. In particular, $c_I(F)$ uses only the subcube supported
on $I$, with all other coordinates zero.

If a rational polynomial of ordinary total degree at most $d$ supplies
the values of $F$, replacing each positive power $X_i^k$ by $X_i$
gives that multilinear representative and cannot raise degree.
Its coefficients are integers by \eqref{eq:mobius}. We reduce them
modulo $p$ only after this step; we never invert factorials modulo $p$.
This elementary specialization fits the standard finite-difference
calculus in \cite[Theorem 2.8]{CS}.

For a nonnegative integer $z$, put
\begin{equation}\label{eq:indicator}
 B_q(z)=\binom{z-1}{q-1}\pmod p
       =\begin{cases}1,&q\mid z,\\0,&q\nmid z.\end{cases}
\end{equation}
For $z\ge1$, Lucas's congruence gives the last equality: the lowest $r$
base-$p$ digits of $z-1$ must all be $p-1$. At $z=0$, the generalized
binomial polynomial gives $\binom{-1}{q-1}=(-1)^{q-1}\equiv1\pmod p$.
Binomial representatives of residue indicators are standard
\cite[Theorem 3.6]{Schauz}\cite[Theorem 2.4]{Grynk}; the specialization
above has just been proved directly.

Here $v_p(n)$ denotes the exponent of $p$ in a positive integer $n$.

\begin{lemma}\label{lem:partition}
Let $m\ge1$, $d\ge0$ and $c_i\in\Z$ be integers.
Write $P_c(X)=\symm(c_1X_1,\ldots,c_\ell X_\ell)$. If $|I|=md$, then
\begin{equation}\label{eq:partition}
 c_I\!\left(\binom{P_c-1}{d}\right)
   =A(m,d)\prod_{i\in I}c_i,
 \qquad A(m,d)=\frac{(md)!}{(m!)^d d!}.
\end{equation}
If $m=p^s$, then $A(m,d)$ is a unit modulo $p$ for every $d\ge0$.
\end{lemma}
\begin{proof}
Only the leading term $P_c^d/d!$ can reach $md$ distinct variables.
Its factors must use disjoint $m$-sets. Terms with repeated variables
collapse to fewer than $md$ variables under multilinearization.
The $d!$ orders of each partition cancel the denominator over the
rationals, leaving the number $A(m,d)$ of unordered partitions into
$m$-sets. The case $d=0$ uses empty products and $A(m,0)=1$.

Let $s_p(u)$ denote the base-$p$ digit sum. Legendre's formula and
$s_p(md)=s_p(d)$ give
\[
 \vp(A(m,d))=
 \frac{md-s_p(d)-d(m-1)-(d-s_p(d))}{p-1}=0.
\]
This also shows why the shared-prime-power assumption enters.
\end{proof}

\begin{lemma}\label{lem:baseline}
For $m=p^s$ and $k\ge m$,
\begin{equation}\label{eq:valuation}
 \vp\binom{k}{m}=\vp\left(\left\lfloor\frac{k}{m}\right\rfloor\right).
\end{equation}
Consequently, for any unit $a$ modulo $q$, the value
$a^m\binom{k}{m}$ is nonzero modulo $q$ for $m\le k\le mq-1$.
\end{lemma}
\begin{proof}
Write $k=mu+v$ with $0\le v<m$. Subtracting $m=p^s$ in base $p$
leaves the lowest $s$ digits unchanged and subtracts one from $u$.
The borrow chain has length $\vp(u)$. Kummer's theorem gives
\eqref{eq:valuation}. In the specified interval, $1\le u\le q-1$,
so this valuation is less than $r$. Multiplication by a unit changes
no valuation relevant modulo $q$.
\end{proof}

Legendre's and Kummer's results are recorded in
\cite[Theorems 2.3--2.4]{CGS}; its Proposition 2.6 uses the same
prime-power binomial baseline. Lemma~\ref{lem:baseline} proves the
constant-unit direction of Theorem~\ref{thm:window}, and the full
all-sizes converse in Corollary~\ref{cor:inverse}.

\section{The first residue and the digit lift}

\begin{proof}[Proof of Theorem~\ref{thm:window}]
Assume \eqref{eq:window}, and choose representatives $0\le a_i<q$.
Write
\[
 P_a=\symm(a_1X_1,\ldots,a_\ell X_\ell).
\]

\smallskip\noindent\emph{Agreement modulo $p$.}
Fix a $D$-set $I$. On its supported subcube, $B_q(P_a)$ is one
exactly on supports of size less than $m$. These are automatic zeros;
the hypothesis excludes every other zero on this subcube. Therefore
\begin{align}
 c_I(B_q(P_a))
 &=\sum_{j=0}^{m-1}(-1)^{D-j}\binom Dj\notag\\
 &=(-1)^{D+m-1}\binom{D-1}{m-1}\equiv1\pmod p.\label{eq:boundary}
\end{align}
The alternating partial-binomial identity gives the second line.
The lowest $s$ digits of $D-1$ are all $p-1$, so Lucas gives the last
binomial coefficient one modulo $p$. For odd $p$, $D+m-1=mq-1$
is even; for $p=2$ the sign is immaterial.

To connect the table with the integral polynomial, let
$G=\binom{P_a-1}{q-1}$. Its degree is at most $D$ and its Boolean
values are integers. Lemma~\ref{lem:partition} computes its integral
multilinear coefficient, while \eqref{eq:indicator} and
\eqref{eq:mobius} identify its reduction with \eqref{eq:boundary}.
Hence every $D$-set satisfies
\begin{equation}\label{eq:product}
 A(m,q-1)\prod_{i\in I}a_i\equiv1\pmod p.
\end{equation}
Every index lies in such a set, so every $a_i$ is a unit. For any
distinct $i,j$, choose $D-1$ other indices avoiding both, possible
because $\ell\ge D+1$. Comparing \eqref{eq:product} for the two
extensions and cancelling the common unit product gives
\begin{equation}\label{eq:base}
 a_i\equiv a_j\pmod p\qquad\text{for all }i,j.
\end{equation}

This is the boundary form of the parity mechanism mentioned in the
introduction. If $A,B$ count even and odd zero subsets on an $u$-set,
then \eqref{eq:mobius} gives
$c_I(B_q(P_a))=(-1)^u(A-B)$. Above degree $D$ this coefficient
vanishes; here it is evaluated at $u=D$ and factorized. In particular,
the prime-field case $r=1$ ends with this elementary step.

\smallskip\noindent\emph{One further digit.}
Suppose $1\le t\le r-1$ and the representatives already agree
modulo $h=p^t$. Take $a=\min_i a_i$ and write
\[
 a_i=a+h b_i,\qquad b_i\in\Z_{\ge0},\qquad\min_i b_i=0.
\]
Here $a$ is a unit and $0\le a+h b_i<q$. Set
\[
 P_0=a^m\symm(X_1,\ldots,X_\ell),\qquad P_a=P_0+hQ.
\]
Expanding each product shows that $Q$ is homogeneous of degree $m$
with nonnegative integer coefficients. For an $m$-set $J$, its
coefficient satisfies
\begin{equation}\label{eq:Q}
 Q_J\equiv a^{m-1}\sum_{j\in J}b_j\pmod p.
\end{equation}
After dividing by $h$, every term involving two or more $b_j$ still
has a factor $h$ and vanishes modulo $p$.

By the hypothesis and Lemma~\ref{lem:baseline}, $P_a$ and $P_0$
have the same zero indicator on every Boolean support of size at
most $D$. Vandermonde convolution gives
\[
 \binom{P_0+hQ-1}{q-1}
 =\sum_{j=0}^{q-1}\binom{P_0-1}{q-1-j}\binom{hQ}{j}.
\]
This rational-polynomial identity remains valid when $P_0-1=-1$.
On Boolean inputs $Q\ge0$, and comparison of coefficients in
$(1+Z)^{hQ}=(1+Z^h)^Q$ over $\F_p$ gives zero unless $h\mid j$,
and gives $\binom Qk$ when $j=hk$. Thus the \emph{new} rational
polynomial
\begin{equation}\label{eq:H}
 H=\sum_{k=1}^{\lfloor(q-1)/h\rfloor}
       \binom{P_0-1}{q-1-hk}\binom Qk
\end{equation}
is integer-valued on the Boolean cube and is congruent pointwise
to the difference of those two indicators. In particular, it
vanishes modulo $p$ on all supports of size at most $D$.
We apply degree bounds to this explicit $H$, after the pointwise
replacement, using \eqref{eq:mobius} to compare coefficients.

The $k$th summand of \eqref{eq:H} has ordinary total degree at most
\[
 m\bigl(q-1-(h-1)k\bigr).
\]
These bounds strictly decrease because $h\ge2$. The unique possible
contribution at degree $M=m(q-h)$ is therefore $k=1$. Put
$d=q-1-h$, so $M=m(d+1)$. The term exists since $h\le q/p\le q-1$;
in a lifting step $r\ge2$, and $d\ge q-q/p-1\ge1$.

For an $M$-set $I$, a coefficient of this full degree uses an
$m$-set $J$ from $Q$ and its $md$-element complement from the other
factor. Overlapping supports have fewer than $M$ distinct variables.
Lemma~\ref{lem:partition} first gives the exact identity
\[
 c_I(H)=A(m,d)a^{md}Q(\mathbf1_I).
\]
Indeed, the complementary coefficient is $A(m,d)a^{md}$, independent
of $J$, and $Q(\mathbf1_I)$ is the sum of $Q_J$ over the $m$-sets
$J\subseteq I$. Reducing these coefficients with \eqref{eq:Q} gives
\begin{equation}\label{eq:liftcoef}
 c_I(H)\equiv A(m,d)a^{md+m-1}
             \binom{M-1}{m-1}\sum_{i\in I}b_i\pmod p.
\end{equation}
Here each index belongs to $\binom{M-1}{m-1}$ choices of $J$.
All prefactors are units modulo $p$: use Lemma~\ref{lem:partition},
the unit $a$, and Lucas applied to $M-1$, since $m\mid M$.

Now $M<D$. On the subcube supported on $I$, every support has size
at most $M$, so $H$ vanishes modulo $p$ there. Equation
\eqref{eq:mobius} makes $c_I(H)$ zero, and \eqref{eq:liftcoef} gives
\begin{equation}\label{eq:sums}
 \sum_{i\in I}b_i\equiv0\pmod p\qquad\text{for every }|I|=M.
\end{equation}
No assertion that $H$ vanishes on larger supports is needed.
Since $M\ge m$ and
\[
 \ell-M\ge D+1-M=m(h-1)+1\ge1,
\]
we can compare two $M$-sets sharing $M-1$ indices. Their equations
in \eqref{eq:sums} show that every pair $b_i,b_j$ agrees modulo $p$.
Since $p\mid M$, the subset sums alone would not force this common
residue to vanish. The minimum representative supplies an index with
$b_i=0$, so all $b_i$ vanish modulo $p$. This proves agreement
modulo $p^{t+1}$. Starting from \eqref{eq:base} and
iterating proves agreement modulo $q$. The converse was proved
in Lemma~\ref{lem:baseline}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:inverse}]
For $n=mq-1$, one has $n-D=m-1\ge1$, so every $m$-zero-free
sequence satisfies Theorem~\ref{thm:window}. The full all-sizes
converse is Lemma~\ref{lem:baseline} for $m\le k\le mq-1$.
\end{proof}

\begin{example}[A nontrivial lift modulo $4$]
Take $p=2,q=4,m=2$, so $D=6$ and $\ell\ge7$. The first-residue
step makes every entry odd. Write $a_i=a+2b_i$ using the minimum
representative. In the lift $h=2$, $M=4$ and $d=1$. Formula
\eqref{eq:H} has one term, $H=(P_0-1)Q$, and \eqref{eq:liftcoef}
becomes
\[
 c_I(H)\equiv 3a^3\sum_{i\in I}b_i
          \equiv\sum_{i\in I}b_i\pmod2\qquad(|I|=4).
\]
Every such sum is zero. Exchanging one index shows that all $b_i$
have the same parity; the zero entry makes that parity even.
Thus all entries agree modulo $4$. The coefficient isolates exactly
the next digit without projecting zero-freeness to a smaller modulus.
\end{example}

For completeness, the degree-one endpoint of the original inverse question
is classical. In a zero-sum-free sequence of length $q-1$ in a cyclic group
of order $q$, the nonempty prefix sums in any ordering exhaust its nonzero
elements. Swapping adjacent entries changes only one prefix, which must
therefore stay the same. All entries agree, and their common order must be
$q$. At $q=2$ the conclusion is immediate. A stronger ordinary cyclic
inverse theorem is \cite[Theorem 8]{SC}; no novelty is claimed here.

\section{Scope, further extensions, and assurance}

\paragraph{Scope and further directions.}
The principal claims concern shared-prime-power parameters, indexed
subsequences and the precise window in Theorem~\ref{thm:window}.
They do not classify degree two over odd prime-power rings or arbitrary
moduli. No optimal-length or universal window-sharpness claim is made.
Near-extremal stability is a separate question; no stability theorem or
continuation programme is established by this note.

\paragraph{Research standard, status and verification.}
Preparation and assurance reporting follow AIM-R v2.6 Accepted
\cite{AIMR}. The principal results have candidate status, supported by the
complete algebraic argument above. Their load-bearing components received
proof-aware AI examination; the accompanying report maps that examination
to the present statements. Standard arithmetic facts are cited and their
needed specializations are proved. Finite checks are corroboration rather
than premises of the universal result. No formal verification or qualified
human mathematical examination has been recorded. The report separates
mathematical support, review and exposition assessment.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility for
release decisions and corrections. OpenAI systems assisted with the
mathematics, computation, literature assessment and writing.
Claude (Anthropic) provided adversarial AI review of the inverse-theorem
component and identified its weaker-hypothesis formulation. \mbox{ChatGPT} (OpenAI)
provided adversarial AI review of the full version 0.1 paper, proof and
support; the report records the examined editions, coverage and subsequent
exposition changes. Project direction is not independent human mathematical
verification.

\paragraph{Tool and Computational Resource Disclosure.}
Python standard-library programs using exact integer arithmetic provide
small finite falsification and coefficient controls. They require no
solver, accelerator or external AI service to replay. LaTeX supplies the
typesetting. Versions, tested domains and measured local execution costs
are in the report; the proof itself has no computational premise.

\paragraph{Reproducibility and supporting material.}
The accompanying \path{DAVENPORT_SUPPORT_v1.zip}, version 1,
contains \texttt{START\_HERE.md}, the paper source, exact reviewed inputs,
claim coverage, a Public Research Assurance Record, and the
\emph{Verification and Reproducibility Report} at
\path{verification/REPORT.md}. Its entry guide distinguishes reading
the proof, running finite controls and inspecting review evidence. The
support identifies this exact paper edition; no private conversation is
needed to inspect the mathematics.

\paragraph{Reuse and declarations.}
Original paper and support material are offered under CC0 1.0; third-party
material retains its applicable rights. The support identifies provenance
and any corresponding rights limits.

\paragraph{Corrections.}
Reports should identify the edition and affected statement and may be
submitted at \url{https://tally.so/r/XxVr7O}. Released editions will be
preserved and substantive corrections linked to the affected versions,
following the AIM-R correction process.


\begin{thebibliography}{9}
\bibitem{CGS} Y. Caro, B. Girard and J. R. Schmitt,
\emph{Higher Degree Davenport Constants over Finite Commutative Rings},
Integers \textbf{21} (2021), A120.
\href{https://arxiv.org/abs/2102.06050v2}{arXiv:2102.06050v2}.
\bibitem{BS} R. C. Baker and W. M. Schmidt,
\emph{Diophantine problems in variables restricted to the values $0$ and $1$},
J. Number Theory \textbf{12} (1980), 460--486; addendum
\textbf{13} (1981), 270. The parity method is used here in the form
attributed and applied in \cite[Theorems 2.1--2.2]{CGS}.
\bibitem{Schauz} U. Schauz,
\emph{Classification of Polynomial Mappings Between Commutative Groups},
J. Number Theory \textbf{139} (2014), 1--28.
\href{https://arxiv.org/abs/1212.5522v3}{arXiv:1212.5522v3}.
\bibitem{Grynk} D. J. Grynkiewicz,
\emph{A Generalization of the Chevalley--Warning and Ax--Katz Theorems
with a View Towards Combinatorial Number Theory},
Combinatorica \textbf{43} (2023), 1179--1213.
\href{https://arxiv.org/abs/2208.12895}{arXiv:2208.12895}.
\bibitem{CS} P. L. Clark and U. Schauz,
\emph{Functional degrees and arithmetic applications II:
The Group-Theoretic Prime Ax-Katz Theorem} (2023).
\href{https://arxiv.org/abs/2305.01304}{arXiv:2305.01304}.
\bibitem{SC} S. Savchev and F. Chen,
\emph{Long Zero-Free Sequences in Finite Cyclic Groups},
Discrete Math. \textbf{307} (2007), 2671--2679.
\href{https://arxiv.org/abs/math/0602568}{arXiv:math/0602568}.
\bibitem{AIMR} R. Barritz,
\emph{AI Assisted Mathematical Research Public Release Standard (AIM-R)},
v2.6 Accepted (2026).
\href{https://doi.org/10.5281/zenodo.23575097}{doi:10.5281/zenodo.23575097}.
\end{thebibliography}
\end{document}